\documentclass[12pt]{article}
\usepackage{times}
\usepackage[fleqn]{amsmath}
\usepackage{amsfonts,amsthm,amssymb,mathrsfs}
\usepackage{txfonts}
\usepackage{cite}
\usepackage{indentfirst}
\usepackage{color}
\usepackage[colorlinks=true,anchorcolor=blue,filecolor=blue,linkcolor=blue,urlcolor=black,citecolor=blue]{hyperref}
\hypersetup{pdftitle={A proof of Kaneko's conjecture on the leaf distance of spanning trees},
            pdfauthor={Guoyan Ao, Ruifang Liu}}
\evensidemargin=\oddsidemargin\topmargin=-1.5cm

\newtheorem{thm}{Theorem}[section]
\newtheorem{conj}{Conjecture}[section]
\newtheorem{claim}{Claim}
\newtheorem{lem}{Lemma}[section]
\newtheorem{fact}{Fact}[section]
\renewcommand{\proofname}{\normalfont\bfseries Proof}

\begin{document}
\title{A proof of Kaneko's conjecture on the spanning trees with leaf distance at least $d$ \footnote{Supported
by the National Natural Science Foundation of China (No. 12371361),
Program for Young Talents of Science and Technology in Universities of Inner Mongolia Autonomous Region (No. NJYT25037)
and Scientific Research Funding Project of Hulunbuir University (No. 2025BSJJ17).}}

\author{{\bf Guoyan Ao$^{a}$}, {\bf Ruifang Liu$^{b}$}\thanks{Corresponding author.
E-mail addresses: aoguoyan@163.com (G. Ao), rfliu@zzu.edu.cn (R. Liu).}\\
{\footnotesize $^a$ School of Mathematics and Physics, Hulunbuir University, Hailar, Inner Mongolia 021008, China} \\
{\footnotesize $^b$  School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China}}

\date{}
\maketitle
{\flushleft\large\bf Abstract}
The leaf distance of a tree is the minimum distance between two distinct leaves of the tree.
For a graph $G$, let $i(G)$ denote the number of isolated vertices of $G$.
Let $d\geq 3$ be an integer and let $G$ be a connected graph of order $n\geq d+1$.
Kaneko [Discrete Appl. Math. 115 (2001) 73-76] conjectured that if
$i(G-S)<2|S|/(d-2)$ for every nonempty subset $S$ of $V(G)$, then $G$ has a spanning tree
with leaf distance at least $d$. In this paper, we prove that if
$|N_G(X)|>(d-2)|X|/2$ for every nonempty independent set $X$ of even cardinality in $G$,
then $G$ has a spanning tree with leaf distance at least $d$ and with the minimum
number of leaves among all spanning trees of $G$.
As a consequence, we completely confirm Kaneko's conjecture.

\begin{flushleft}
\end{flushleft}

\section{Introduction}

Throughout this paper, $G$ denotes a simple, undirected and connected graph of order $n$
with vertex set $V(G)$ and edge set $E(G)$, and $d$ is an integer with $3\leq d\leq n-1$.
For any vertex $u\in V(G)$, let $d_G(u)$ and $N_G(u)$ denote the degree and the set of neighbors
of $u$ in $G$, respectively. For $X\subseteq V(G)$, let $N_G(X)=\bigcup_{x\in X}N_G(x)$
and let $G[X]$ be the subgraph of $G$ induced by $X$.
We write $G-X=G[V(G)\setminus X]$.
We use $i(G)$ and $\alpha(G)$ to denote the number of isolated
vertices and the independence number of $G$, respectively.

Let $T$ be a spanning tree of $G$ and let $L(T)$ denote the set of leaves of $T$.
Flandrin et al. \cite{Flandrin2008} proved that if $m\geq 2$ is an integer and
$|N_G(X)|>m(n-m)/(m+1)$ for every independent set $X$ of $m$ vertices in $G$,
then $G$ has a spanning tree with at most $m$ leaves.
Kaneko \cite{Kaneko2001} introduced the concept of leaf degree of a spanning tree.
The \emph{leaf degree of a vertex $v\in V(T)$} is defined as the number of leaves
adjacent to $v$ in $T$. If $T$ has at least three vertices and $v$ is a leaf of $T$,
then the leaf degree of $v$ is zero. The \emph{leaf degree of $T$} is the maximum
leaf degree among all vertices of $T$.
Kaneko gave the following necessary and sufficient condition for a connected graph
to contain a spanning tree with leaf degree at most $k$.

\begin{thm}[Kaneko \cite{Kaneko2001}]\label{th6}
Let $G$ be a connected graph of order at least four and let
$k\geq 1$ be an integer. Then $G$ has a spanning tree with
leaf degree at most $k$ if and only if
$i(G-S)<(k+1)|S|$ for every nonempty subset $S\subseteq V(G)$.
\end{thm}

Using Theorem~\ref{th6}, Ao, Liu and Yuan \cite{Ao2023} obtained sharp spectral
conditions for $G$ to have a spanning tree with leaf degree at most $k$.
Given a lower bound on the minimum degree of $G$, Lin, Liu and You
\cite{LinLiuYou2025} obtained sharp conditions in terms of its size,
adjacency spectral radius or signless Laplacian spectral radius.

The \emph{leaf distance} of a tree $T$ is the minimum distance in $T$ between two distinct leaves.
Kaneko proposed the following conjecture.

\begin{conj}[Kaneko~\cite{Kaneko2001}]\label{conj:Kaneko}
Let $G$ be a connected graph of order $n\geq d+1$, where $d\geq 3$ is an integer.
If
\[
   i(G-S)<\frac{2|S|}{d-2}
\]
for every nonempty subset $S$ of $V(G)$, then $G$ has a spanning tree with leaf distance
at least $d$.
\end{conj}

Observe that a tree of order at least three has leaf distance
at least three if and only if its leaf degree is at most one.
Hence Theorem~\ref{th6} with $k=1$ implies
Conjecture~\ref{conj:Kaneko} for $d=3$.
Kaneko, Kano and Suzuki \cite{Kaneko2007} confirmed
Conjecture~\ref{conj:Kaneko} for $d=4$.
Erbes, Molla, Mousley and Santana \cite{Erbes2017} observed that the condition in
Conjecture~\ref{conj:Kaneko} is equivalent to
\begin{equation}\label{eq:all}
   |N_G(X)|>\frac{d-2}{2}|X|
\end{equation}
for every nonempty independent set $X$ of $G$.
Egawa and Ozeki \cite{Egawa2014,Egawa2015} studied the existence of
spanning trees with prescribed lower bounds on vertex degrees.
Their results imply that if (\ref{eq:all}) holds for $d=4$, then
for every independent set $X$ of $G$, there exists a spanning tree
$T$ of $G$ such that $X\cap L(T)=\emptyset$.

For $4\leq d\leq n-1$, Erbes et al. \cite{Erbes2017} proved that if (\ref{eq:all}) holds for every
nonempty independent set $X$ of even cardinality in $G$ and either
$\alpha(G)\leq 5$ or $d\geq n/3$, then $G$ has a spanning tree with
leaf distance at least $d$.
They further asked whether
the same conclusion holds for $d=4$ without any
restriction on $\alpha(G)$.

In this paper, we show that for $3\leq d\leq n-1$, a connected graph $G$ of order $n$
has a spanning tree with leaf distance at least $d$ if (\ref{eq:all}) holds for every
nonempty independent set $X$ of even cardinality in $G$.
Moreover, such a tree can be chosen to have the minimum number of leaves among all
spanning trees of $G$.

\goodbreak
\begin{samepage}
\begin{thm}\label{thm:main}
Let $G$ be a connected graph of order $n\geq d+1$, where $d\geq 3$ is an integer.
Suppose that for every positive integer $k$ and every independent set $X$ of $G$
with $|X|=2k$, we have
\begin{equation}\label{eq:even}
   |N_G(X)|>k(d-2).
\end{equation}
Then $G$ has a spanning tree $T$ with leaf distance at least $d$ such that
$|L(T)|$ is minimum among all spanning trees of $G$.
\end{thm}
\end{samepage}

As a direct consequence of Theorem~\ref{thm:main}, we obtain
the following result, which confirms Conjecture~\ref{conj:Kaneko}.

\begin{thm}\label{thm:Kaneko}
Let $G$ be a connected graph of order $n\geq d+1$, where $d\geq 3$ is an integer.
Suppose that for every nonempty subset $S$ of $V(G)$, we have
\begin{equation}\label{eq:Kaneko}
   i(G-S)<\frac{2|S|}{d-2}.
\end{equation}
Then $G$ has a spanning tree with leaf distance at least $d$.
\end{thm}

In view of the equivalence of (\ref{eq:all}) and (\ref{eq:Kaneko}),
the condition in Theorem~\ref{thm:Kaneko} implies that in
Theorem~\ref{thm:main} for every $d\geq 3$.
When $d=3$, the two conditions are equivalent.
To prove the converse, assume that (\ref{eq:even}) holds
and let $S$ be a nonempty subset of $V(G)$.
Suppose, to the contrary, that $G-S$ has at least $2|S|$ isolated vertices.
Let $X$ consist of any $2|S|$ of these vertices.
Since each vertex of $X$ is isolated in $G-S$, all its neighbors in $G$ lie in $S$.
Thus $X$ is an independent set of $G$ and $N_G(X)\subseteq S$.
Applying (\ref{eq:even}) to $X$ with $k=|S|$ and $d=3$, we obtain
$|S|\geq |N_G(X)|>\frac{|X|}{2}=|S|$,
a contradiction. Hence $i(G-S)<2|S|$, as required by (\ref{eq:Kaneko}) for $d=3$.

For $d\geq 4$, the condition in Theorem~\ref{thm:main} is strictly weaker than
that in Theorem~\ref{thm:Kaneko}.
For example, let $G$ be obtained from $K_d$ by adding
a pendant vertex $u$ adjacent to a vertex $v$ of $K_d$.
Since $V(K_d)$ is a clique, every nonempty independent set of even cardinality
in $G$ has the form $X=\{u,w\}$ with $w\in V(K_d)\setminus\{v\}$.
Then $N_G(X)=V(K_d)\setminus\{w\}$, so $|N_G(X)|=d-1>d-2$.
Thus (\ref{eq:even}) holds. However, for $S=\{v\}$, the graph $G-S$ consists
of $K_{d-1}$ and the isolated vertex $u$, so $i(G-S)=1\geq 2|S|/(d-2)$.
Thus $G$ satisfies (\ref{eq:even}) but does not satisfy (\ref{eq:Kaneko}).

\section{Preliminaries}\label{sec:pre}

In this section, we establish some preliminary results that will be
used in the proof of Theorem~\ref{thm:main}.
Let $r$ denote the minimum number of leaves among all spanning trees of $G$.

\begin{lem}\label{lem:leaves}
Let $T$ be a spanning tree of $G$ with $|L(T)|=r$. If $r\geq 3$, then $L(T)$ is an independent set of $G$.
\end{lem}

\begin{proof}
Suppose, to the contrary, that $xy\in E(G)$ for some $x,y\in L(T)$.
Let $P$ be the $(x,y)$-path in $T$. Since $r\geq 3$, there is a leaf of $T$
outside $P$. The path from this leaf to $P$ first meets $P$ at an internal
vertex $v$, as $x$ and $y$ are leaves. Hence $d_T(v)\geq 3$.
Also, $xy\notin E(T)$, and $P+xy$ is the unique cycle of $T+xy$.
Let $e=vw$ be an edge of $P$ incident with $v$. Then $T'=T+xy-e$ is a spanning tree of $G$.
The addition of $xy$ reduces the number of leaves by two. Since $d_{T'}(v)\geq 2$,
only $w$ can become a leaf when $e$ is deleted. Hence $|L(T')|\leq r-1$,
which contradicts the choice of $r$.
\end{proof}

Let $T$ be a spanning tree of $G$. For each $v\in V(G)$, choose a set $M(v)$ of at most
two edges of $T$ incident with $v$. We say that an edge in $M(v)$ is \emph{marked at $v$}.
An edge may be marked at both ends, at one end or at neither end.
Write $M=(M(v))_{v\in V(G)}$.

\begin{fact}\label{fact:count}
For any choice of $T$ and $M$, we have
\begin{equation}\label{eq:count}
   \sum_{v\in V(G)}|M(v)|\leq\sum_{v\in V(G)}\min\{2,d_T(v)\}
   =2n-|L(T)|\leq 2n-r.
\end{equation}
Equality holds throughout if and only if $|L(T)|=r$ and
$|M(v)|=\min\{2,d_T(v)\}$ for every $v\in V(G)$.
\end{fact}

\begin{proof}
Summing $|M(v)|\leq\min\{2,d_T(v)\}$ over all vertices gives the first inequality
in (\ref{eq:count}), with equality exactly when each vertex attains its bound.
Each leaf contributes one to the sum of the bounds and each other vertex contributes two.
Since $|L(T)|\geq r$, we have
\[
   \sum_{v\in V(G)}\min\{2,d_T(v)\}
   =|L(T)|+2(n-|L(T)|)=2n-|L(T)|\leq 2n-r,
\]
with equality if and only if $|L(T)|=r$.
\end{proof}

Let $\mathcal{T}_1$ be the family of all pairs $(T,M)$ attaining equality in (\ref{eq:count}).
To see that $\mathcal{T}_1\neq\emptyset$, take a spanning tree $T$ with $r$ leaves and
mark $\min\{2,d_T(v)\}$ edges at each vertex $v$.
By Fact~\ref{fact:count}, if an exchange of edges yields a spanning tree $T'$ of $G$
with a marking $M'$ having $2n-r$ marks in total and at most two at each vertex,
then $(T',M')\in\mathcal{T}_1$ and $|L(T')|=r$.

For $(T,M)\in\mathcal{T}_1$, consider the spanning subgraph of $T$ whose edges
are those marked at both ends. It is acyclic, and every vertex has degree at
most two since at most two edges are marked there. Its components are therefore
paths, possibly trivial, and their vertex sets partition $V(G)$. Denote the family
of these paths by $\mathcal{P}=\mathcal{P}(T,M)$. We regard the unique vertex of
a trivial path as its endvertex.

We orient each edge marked at exactly one end from its marked end to its other end.
We call such an edge an \emph{arc} and write $u\to v$ for the arc from $u$ to $v$.
The vertices $u$ and $v$ lie on distinct paths of $\mathcal{P}$, since otherwise
the path between them together with $uv$ would form a cycle in $T$.
As $uv$ is marked at $u$, at most one edge incident with $u$ is marked at both ends.
Thus $u$ is an endvertex of its path. Edges marked at neither end are left unoriented.

We call a path of $T$ a \emph{short path} if its endvertices are two distinct leaves of $T$
and it has at most $d$ vertices. Since a path of order $q$ has length $q-1$,
$T$ has leaf distance less than $d$ if and only if it contains a short path.
Let $Q$ be a short path of $T$.
For each $v\in V(Q)$, replace $M(v)$ by the set of edges of $Q$ incident with $v$,
and leave all other marks unchanged. Denote the resulting choice by $M_Q$.

\begin{fact}\label{fact:split}
Let $(T,M)\in\mathcal{T}_1$ and let $Q$ be a short path of $T$.
Then $(T,M_Q)\in\mathcal{T}_1$. Moreover, $\mathcal{P}(T,M_Q)$ consists of $Q$ and
all components of $P-V(Q)$ for $P\in\mathcal{P}(T,M)$.
\end{fact}

\begin{proof}
Each endvertex of $Q$ is a leaf of $T$ and each internal vertex has degree
at least two in $T$. By Fact~\ref{fact:count}, for every $v\in V(Q)$,
\[
   |M(v)|=\min\{2,d_T(v)\}=d_Q(v)=|M_Q(v)|.
\]
The marks at all other vertices are unchanged, so $(T,M_Q)\in\mathcal{T}_1$.
Under $M_Q$, every edge of $Q$ is marked at both ends, and no edge leaving
$Q$ is marked at its end in $Q$. Thus $Q$ is a component of the new forest.
On $V(G)\setminus V(Q)$ the two forests have exactly the same edges,
so the remaining components are precisely those of $P-V(Q)$ for $P\in\mathcal{P}(T,M)$.
\end{proof}

We next describe how to choose a pair $(T,M)\in\mathcal{T}_1$.
At each step, among the paths not yet fixed, we fix those of order greater
than $d$ and those from which an arc goes to a previously fixed path.
We shall show that every short path is vertex-disjoint from all the fixed paths.

Let $F_1=\emptyset$. At the beginning of the $i$th step, we have a nonempty family
$\mathcal{T}_i\subseteq\mathcal{T}_1$ and a set $F_i$ which is the union of the vertex sets
of the paths fixed in the preceding steps. Each fixed path is a member of $\mathcal{P}(T,M)$
for every $(T,M)\in\mathcal{T}_i$.
For $(T,M)\in\mathcal{T}_i$, let $\mathcal{B}_i(T,M)$ be the family of all paths
$P\in\mathcal{P}(T,M)$ disjoint from $F_i$ such that either $|V(P)|>d$ or there is
an arc from $V(P)$ to $F_i$. Let
\[
   B_i(T,M)=\bigcup_{P\in\mathcal{B}_i(T,M)}V(P).
\]
\goodbreak
\begin{samepage}
We choose $(T,M)\in\mathcal{T}_i$ according to the following rules.

\smallskip
\noindent (i) Choose $(T,M)$ such that the number of arcs from $F_i$ to $V(G)\setminus F_i$
is as small as possible.

\smallskip
\noindent (ii) Among all pairs satisfying (i), choose $(T,M)$ such that the number of edges
of $T$ joining $F_i$ and $V(G)\setminus F_i$ is as large as possible.

\smallskip
\noindent (iii) Among all pairs satisfying (i) and (ii), choose $(T,M)$ such that
$|B_i(T,M)|$ is as small as possible.
\end{samepage}

\smallskip
Let $\mathcal{T}_i^*$ be the family of all pairs in $\mathcal{T}_i$ satisfying (i)--(iii).
Since $\mathcal{T}_i$ is finite and nonempty, each successive extremum is attained.
Thus $\mathcal{T}_i^*\neq\emptyset$, and the three quantities in (i)--(iii)
have the same values for all pairs in $\mathcal{T}_i^*$.
Choose $(T_i,M_i)\in\mathcal{T}_i^*$.
If $B_i(T_i,M_i)=\emptyset$, we stop and let $s=i$.
Otherwise, we fix all paths in $\mathcal{B}_i(T_i,M_i)$ and let
\[
   F_{i+1}=F_i\cup B_i(T_i,M_i).
\]
Let $\mathcal{T}_{i+1}$ consist of all pairs $(T,M)\in\mathcal{T}_i^*$ for which
each newly fixed path is a member of $\mathcal{P}(T,M)$ and
$T[F_{i+1}]=T_i[F_{i+1}]$, with the marks on each edge agreeing at each end.
Since $(T_i,M_i)\in\mathcal{T}_{i+1}$, this family is nonempty.
All previously fixed paths are retained because $\mathcal{T}_{i+1}\subseteq\mathcal{T}_i$.
Each step at which the procedure continues adds at least one vertex to $F_i$.
Since $|F_i|\leq n$, the procedure terminates. For $1\leq i<s$, we have
\[
   \mathcal{T}_{i+1}\subseteq\mathcal{T}_i^*\subseteq\mathcal{T}_i
   \quad\mbox{and}\quad F_i\subsetneq F_{i+1}.
\]

Moreover, for each such $i$ and every $(T,M)\in\mathcal{T}_{i+1}$, we have
\[
   B_i(T,M)=B_i(T_i,M_i).
\]
Indeed, every path fixed at step $i$ remains a member of $\mathcal{P}(T,M)$.
If such a path has at most $d$ vertices, then it has an arc to $F_i$ under $M_i$.
Both ends of this arc lie in $F_{i+1}$, so the arc is preserved under $M$.
Hence $B_i(T_i,M_i)\subseteq B_i(T,M)$. Equality follows from (iii), since
both pairs belong to $\mathcal{T}_i^*$.

\begin{lem}\label{lem:avoid}
Let $1\leq i\leq s$ and $(T,M)\in\mathcal{T}_i$. If $Q$ is a short path of $T$,
then $V(Q)\cap F_i=\emptyset$ and $(T,M_Q)\in\mathcal{T}_i$.
\end{lem}

\begin{proof}
We proceed by induction on $i$. For $i=1$, we have $F_1=\emptyset$ and
$(T,M_Q)\in\mathcal{T}_1$ by Fact~\ref{fact:split}.
Suppose that the assertion holds for some $i<s$.
Let $(T,M)\in\mathcal{T}_{i+1}\subseteq\mathcal{T}_i^*$ and let $Q$ be a short path of $T$.
By the induction hypothesis, $V(Q)\cap F_i=\emptyset$ and $(T,M_Q)\in\mathcal{T}_i$.

For both pairs, $F_i$ is a union of vertex sets of paths in the corresponding
partition. Thus no edge joining $F_i$ and $V(G)\setminus F_i$ is marked at both ends.
Such an edge is an arc directed out of $F_i$ if and only if it is marked at its
end in $F_i$. Since $M_Q$ agrees with $M$ at every vertex of $F_i$, the number
of arcs in (i) is unchanged. The number of edges in (ii) is also unchanged
since the tree is still $T$. Hence $(T,M_Q)$ satisfies both (i) and (ii).

By Fact~\ref{fact:split}, $Q$ is a member of $\mathcal{P}(T,M_Q)$.
All marks at vertices of $Q$ are on edges of $Q$, so no arc goes from $V(Q)$ to $F_i$.
As $|V(Q)|\leq d$, we have $Q\notin\mathcal{B}_i(T,M_Q)$.
Let $P'\neq Q$ be a path of $\mathcal{P}(T,M_Q)$ disjoint from $F_i$.
By Fact~\ref{fact:split}, $P'$ is a component of $P-V(Q)$ for some
$P\in\mathcal{P}(T,M)$. Since $F_i$ is a union of whole paths, $P$ is disjoint from $F_i$.
If $P\notin\mathcal{B}_i(T,M)$, then $|V(P')|\leq |V(P)|\leq d$ and no arc goes
from $V(P)$ to $F_i$ under $M$. Each edge joining $V(P')$ to $F_i$ has both ends
outside $Q$, so its marks are unchanged. Thus $P'\notin\mathcal{B}_i(T,M_Q)$.
Consequently,
\begin{equation}\label{eq:inclusion}
   B_i(T,M_Q)\subseteq B_i(T,M)\setminus V(Q).
\end{equation}
By (iii) and (\ref{eq:inclusion}),
\[
   |B_i(T,M)|\leq |B_i(T,M_Q)|
   \leq |B_i(T,M)|-|B_i(T,M)\cap V(Q)|.
\]
Hence $B_i(T,M)\cap V(Q)=\emptyset$ and equality holds throughout.
In particular, $(T,M_Q)\in\mathcal{T}_i^*$.

Since $(T,M)\in\mathcal{T}_{i+1}$, we have
$F_{i+1}=F_i\cup B_i(T_i,M_i)=F_i\cup B_i(T,M)$.
It follows that $V(Q)\cap F_{i+1}=\emptyset$.
By Fact~\ref{fact:split}, each path fixed at step $i$ remains a whole path of
$\mathcal{P}(T,M_Q)$. All marks on the edges of $T[F_{i+1}]$ are unchanged.
These are precisely the additional requirements for $(T,M_Q)\in\mathcal{T}_{i+1}$.
\end{proof}

We shall use the following fact when replacing edges of $T$.

\begin{fact}\label{fact:preserve}
Let $1\leq i\leq s$, $(T,M)\in\mathcal{T}_i^*$ and $(T',M')\in\mathcal{T}_1$.
Suppose that $\mathcal{P}(T',M')=\mathcal{P}(T,M)$ and that $T$ and $T'$
have the same edges with at least one end in $F_i$, with the marks on each
such edge agreeing at each end. Then $(T',M')\in\mathcal{T}_i^*$.
\end{fact}

\begin{proof}
For $1\leq j\leq i$, we have $F_j\subseteq F_i$ and $(T,M)\in\mathcal{T}_j^*$.
We start with $(T',M')\in\mathcal{T}_1$.
Suppose that $(T',M')\in\mathcal{T}_j$ for some $j\leq i$.
All edges joining $F_j$ and $V(G)\setminus F_j$ and their marks are the same
for the two pairs. Thus the quantities in (i) and (ii) agree.
Since the paths and the arcs directed into $F_j$ also agree,
$B_j(T',M')=B_j(T,M)$. Hence $(T',M')$ attains the same three extrema
as $(T,M)$ and belongs to $\mathcal{T}_j^*$.

If $j<i$, then every path fixed at step $j$ belongs to $\mathcal{P}(T',M')$.
Also, $F_{j+1}\subseteq F_i$, so $T'[F_{j+1}]=T[F_{j+1}]$ with the same marks.
Since $(T,M)\in\mathcal{T}_{j+1}$, these two properties give
$(T',M')\in\mathcal{T}_{j+1}$. Repeating this argument up to $j=i$
gives $(T',M')\in\mathcal{T}_i^*$.
\end{proof}

Let $F=F_s$. By the choice of $s$, $B_s(T_s,M_s)=\emptyset$.
Since all pairs in $\mathcal{T}_s^*$ attain the same minimum in (iii),
$B_s(T,M)=\emptyset$ for every $(T,M)\in\mathcal{T}_s^*$.
Thus, for each such pair and every path $P\in\mathcal{P}(T,M)$ disjoint from $F$, we have
\begin{equation}\label{eq:final}
   |V(P)|\leq d\quad\mbox{and there is no arc from } V(P) \mbox{ to } F.
\end{equation}

\begin{lem}\label{lem:leaf}
Let $(T,M)\in\mathcal{T}_s^*$. Then $N_G(L(T)\setminus F)\cap F=\emptyset$.
\end{lem}

\begin{proof}
Suppose, to the contrary, that $xy\in E(G)$, where $x\in L(T)\setminus F$ and $y\in F$.
Let $P$ be the member of $\mathcal{P}(T,M)$ containing $x$.
Since $F$ is a union of vertex sets of fixed paths, $V(P)\cap F=\emptyset$.
If $xy\in E(T)$, then $xy$ is the unique edge incident with $x$ in $T$ and is
marked at $x$ by Fact~\ref{fact:count}. It cannot be marked at $y$, since otherwise
$y\in V(P)$. Thus $x\to y$ would be an arc from $V(P)$ to $F$, which contradicts
the second assertion in (\ref{eq:final}). Hence $xy\notin E(T)$.

Let $uw$ be the first edge leaving $P$ on the $(x,y)$-path in $T$ from $x$ to $y$,
where $u\in V(P)$ and $w\notin V(P)$. Since $uw$ lies on the unique cycle of
$T+xy$, the graph $T'=T+xy-uw$ is a spanning tree of $G$.
Mark $xy$ only at $x$ and keep the marks on all common edges of $T$ and $T'$.
Denote the resulting marking by $M'$. Only $x$ receives a new mark, and
$|M(x)|=1$. Thus at most two edges are marked at each vertex under $M'$.

Since $uw$ joins distinct paths of $\mathcal{P}(T,M)$, it is marked at most once.
If $uw$ is unmarked, then the total number of marks in $(T',M')$ is $2n-r+1$,
which contradicts the upper bound in Fact~\ref{fact:count}.
Thus $uw$ is marked exactly once, and the total number of marks remains $2n-r$.
By Fact~\ref{fact:count}, $(T',M')\in\mathcal{T}_1$.
Neither exchanged edge is marked at both ends, so
$\mathcal{P}(T',M')=\mathcal{P}(T,M)$.

Let $i$ be the least index such that $\{w,y\}\cap F_i\neq\emptyset$.
Since $F_1=\emptyset$ and $y\in F_s$, we have $2\leq i\leq s$.
By the nesting of the families, $(T,M)\in\mathcal{T}_{i-1}^*\cap\mathcal{T}_i^*$.
Neither exchanged edge meets $F_{i-1}$, since $u,x\notin F$ and
$w,y\notin F_{i-1}$. By Fact~\ref{fact:preserve}, $(T',M')\in\mathcal{T}_{i-1}^*$.
Both exchanged edges have an end outside $F_i$, so $T'[F_i]=T[F_i]$ with the
same marks. Since the paths fixed at step $i-1$ are also unchanged,
$(T',M')\in\mathcal{T}_i$.

If $w\in F_i$, then $uw$ must be oriented as $w\to u$, since $u\to w$
is excluded by (\ref{eq:final}). The new arc $x\to y$ does not leave $F_i$,
as $x\notin F_i$. Thus the number of arcs in (i) decreases by one,
which contradicts the minimality condition in (i).
If $w\notin F_i$, then $y\in F_i$. Both ends of $uw$ lie outside $F_i$,
whereas $x\to y$ enters $F_i$. Hence the number of arcs in (i) is unchanged
and the number of edges in (ii) increases by one, which contradicts the
maximality condition in (ii).
\end{proof}

\section{Proofs of Theorems~\ref{thm:main} and~\ref{thm:Kaneko}}\label{sec:proof}

\begin{proof}[\proofname\ of Theorem~\ref{thm:main}]
Let $r$ be the minimum number of leaves among all spanning trees of $G$.
Every tree of order at least two has at least two leaves.
If $r=2$, a spanning tree with $r$ leaves must be a path, since each component
obtained by deleting a vertex of degree at least three would contain a leaf
of the tree. This path has length $n-1\geq d$, as required.
We may therefore assume that $r\geq 3$.
Suppose, to the contrary, that every spanning tree of $G$ with $r$ leaves
has leaf distance less than $d$.

Choose $(T,M)\in\mathcal{T}_s^*$ and let $\mathcal{P}=\mathcal{P}(T,M)$ and $F=F_s$.
Since $(T,M)\in\mathcal{T}_1$, we have $|L(T)|=r$ by Fact~\ref{fact:count}.
Thus $T$ contains a short path $Q$. Applying Lemma~\ref{lem:avoid} with $i=s$,
we obtain $V(Q)\subseteq V(G)\setminus F$. In particular, $V(G)\setminus F\neq\emptyset$.
Let $\mathcal{P}_0$ be the family of all paths of $\mathcal{P}$ disjoint from $F$.
Since $F$ is a union of vertex sets of members of $\mathcal{P}$, the vertex sets
of the paths in $\mathcal{P}_0$ partition $V(G)\setminus F$.
By (\ref{eq:final}), each such path has at most $d$ vertices.

Let $A$ be the set of edges of $T$ with both ends outside $F$ and exactly one
marked end. Let $H_1,\ldots,H_m$ be the components of $T-A$.
Each deletion adds one component, so $|A|=m-1$.
Contracting each $H_j$ to $h_j$ in $T$ gives a connected graph with $m$ vertices
and $m-1$ edges, hence a tree $R$. Each edge of $R$ inherits the orientation
of the corresponding edge in $A$. Since no path in $\mathcal{P}$ uses an edge
of $A$, each lies in a single $H_j$.

Every $H_j$ contains a member of $\mathcal{P}_0$.
For $m=1$, this follows from $V(G)\setminus F\neq\emptyset$.
For $m\geq 2$, the vertex $h_j$ is incident with an edge of $R$.
The corresponding edge of $A$ has an end in $V(H_j)\setminus F$,
and the path of $\mathcal{P}_0$ containing this end lies in $H_j$.

Let $D$ be the digraph with vertex set $\{h_1,h_2,\ldots,h_m\}$ in which, for $j\neq\ell$,
$h_j\to h_\ell$ is an arc if and only if some endvertex $x$ of a path of
$\mathcal{P}_0$ in $H_j$ is adjacent in $G$ to a vertex $y\in V(H_\ell)\setminus F$.
We say that $xy$ represents this arc, with $x$ in $H_j$.
Every arc of $R$ is an arc of $D$, since the marked end of each edge in $A$
is an endvertex of a path of $\mathcal{P}_0$ and its other end is outside $F$.
Contracting the strongly connected components of $D$ and deleting loops gives
an acyclic digraph, since a directed cycle would place all components on it
in one strongly connected component. In a finite acyclic digraph a longest directed path ends at a vertex
of outdegree zero. Hence $D$ has a strongly connected component $C$ with
no arc from $V(C)$ to $V(D)\setminus V(C)$.

\goodbreak
\begin{samepage}
\begin{claim}\label{cl:root}
For each $h_i\in V(C)$, there exists a pair $(T',M')\in\mathcal{T}_s^*$ such that
$\mathcal{P}(T',M')=\mathcal{P}$ and every path of $\mathcal{P}_0$ in $H_i$
is nontrivial and has both endvertices in $L(T')$.
Moreover, for any arc $h_j\to h_i$ of $C$, we may require $T'$ to contain
any one prescribed edge representing this arc.
\end{claim}
\end{samepage}

\begin{proof}[\normalfont Proof]
Fix $h_i\in V(C)$ and let $c=|V(C)|$.
For each $h_j\in V(C)\setminus\{h_i\}$, choose the first arc of a shortest
directed path from $h_j$ to $h_i$ in $C$. Such a path exists since $C$ is
strongly connected. The distance to $h_i$ decreases by one along each chosen
arc, so following the chosen arcs from any vertex leads to $h_i$.
In particular, no two opposite arcs are chosen. The $c-1$ chosen arcs
therefore form a tree directed towards $h_i$.
For each chosen arc $h_j\to h_\ell$, take an edge $xy$ representing it
with $x\in V(H_j)$, and mark $xy$ only at $x$.
If $h_j\to h_i$ is an arc of $C$, the distance from $h_j$ to $h_i$ is one.
Thus this arc is chosen, and we may take the prescribed edge to represent it.

To connect the remaining components, identify all vertices of $C$ in the
underlying tree of $R$ and delete the resulting loops. The resulting multigraph
is connected and has $m-c+1$ vertices. Choose a spanning tree of this multigraph
and take the $m-c$ corresponding edges of $A$ with their original marks.
Each corresponding arc of $R$ has its initial vertex outside $C$.
Indeed, arcs with both ends in $C$ became loops, and no arc of $R$ leaves $C$
since every arc of $R$ belongs to $D$.

Add the two sets of chosen edges to $T-A$ and retain all marks on $T-A$.
The first $c-1$ edges are distinct since they correspond to distinct edges
of the tree directed towards $h_i$. They connect the components $H_j$ with $h_j\in V(C)$.
The other $m-c$ edges connect these and all remaining components, as they
correspond to a spanning tree after the identification. The two sets are disjoint,
since each edge in the second set has an end in some $H_j$ with $h_j\notin V(C)$. Thus the resulting graph $T'$ is connected. As $T-A$ has $n-m$ edges, $T'$ has
$(n-m)+(c-1)+(m-c)=n-1$ edges and is a spanning tree of $G$.
If $c=1$, the first set is empty, and if $c=m$, the second set is empty.

Let $M'$ denote the resulting marking. For $P\in\mathcal{P}_0$ and $v\in V(P)$,
the marks at $v$ retained in $T-A$ are exactly those on the $d_P(v)$ edges
of $P$ incident with $v$. Indeed, any other edge marked at $v$ is marked
only at $v$ and hence is directed out of $v$. By (\ref{eq:final}), its other
end is outside $F$, so this edge belongs to $A$.

For each $h_j\in V(C)\setminus\{h_i\}$, exactly one of the added edges is
marked in $H_j$. Its marked end is an endvertex of a path $P\in\mathcal{P}_0$
and hence retains at most one mark in $T-A$. No added edge is marked in $H_i$.
For $h_j\notin V(C)$, all marks in $H_j$ are among the original marks there.
Thus at most two edges are marked at each vertex. Since the $m-1$ deleted
edges and the $m-1$ added edges each carry one mark, there are still $2n-r$
marks in total. Fact~\ref{fact:count} gives $(T',M')\in\mathcal{T}_1$.

The edges marked at both ends have not changed, so
$\mathcal{P}(T',M')=\mathcal{P}$. All deleted and added edges have both ends
outside $F$. Thus all edges incident with $F$ and their marks are unchanged.
Applying Fact~\ref{fact:preserve} to $F_s$ gives $(T',M')\in\mathcal{T}_s^*$.

Finally, let $P\in\mathcal{P}_0$ lie in $H_i$. Since no added edge is marked
in $H_i$, Fact~\ref{fact:count} gives
\[
   d_P(v)=|M'(v)|=\min\{2,d_{T'}(v)\}\geq 1
   \quad\mbox{for every }v\in V(P).
\]
Thus $P$ is nontrivial. If $v$ is an endvertex of $P$, then $d_P(v)=1$
and hence $d_{T'}(v)=1$. Both endvertices of $P$ are therefore leaves of $T'$.
\end{proof}

Let $\mathcal{P}_C$ be the family of all paths of $\mathcal{P}_0$ contained in some $H_i$
with $h_i\in V(C)$. Denote by $X$ the set of endvertices of all paths in $\mathcal{P}_C$.
Let $k=|\mathcal{P}_C|$. Since $C$ is nonempty and each $H_i$ contains a member
of $\mathcal{P}_0$, we have $k\geq 1$.
By Claim~\ref{cl:root}, all paths of $\mathcal{P}_C$ are nontrivial.
They are pairwise vertex-disjoint, so $|X|=2k$.

For each $x\in X$, let $H_i$ contain $x$.
Applying Claim~\ref{cl:root} with root $h_i$ gives a pair
$(T',M')\in\mathcal{T}_s^*$ with $x\in L(T')\setminus F$.
Thus $N_G(x)\cap F=\emptyset$ by Lemma~\ref{lem:leaf}.
Although the tree $T'$ may depend on $i$, the set $F$ is the same for all
these pairs. Hence $N_G(X)\cap F=\emptyset$.

\goodbreak
\begin{samepage}
\begin{claim}\label{cl:independent}
$X$ is an independent set of $G$.
\end{claim}

\begin{proof}[\normalfont Proof]
Suppose, to the contrary, that $xy\in E(G)$ for some $x,y\in X$.
Let $x\in V(H_i)$ and $y\in V(H_j)$. If $i=j$, Claim~\ref{cl:root}
gives a single spanning tree $T'$ in which both $x$ and $y$ are leaves.
Since $|L(T')|=r\geq 3$ by Fact~\ref{fact:count}, the edge $xy$ contradicts
the conclusion of Lemma~\ref{lem:leaves}.

Suppose that $i\neq j$. Since $y$ is an endvertex of a path of $\mathcal{P}_0$
in $H_j$ and $x\in V(H_i)\setminus F$, the edge $yx$ represents the arc
$h_j\to h_i$ of $D$. Both vertices of this arc belong to $C$.
Apply Claim~\ref{cl:root} with root $h_i$ and prescribe the edge $yx$.
Then $x$ is a leaf of $T'$. However, the nontrivial path of $\mathcal{P}_C$
containing $x$ is still a member of $\mathcal{P}(T',M')$.
Its edge incident with $x$ lies in $H_i$ and is distinct from $yx$.
Thus $d_{T'}(x)\geq 2$, a contradiction.
\end{proof}
\end{samepage}

Let $z\in N_G(X)$ and choose $x\in X$ adjacent to $z$.
Let $x\in V(H_i)$ and $z\in V(H_j)$. We have $h_i\in V(C)$ and $z\notin F$.
If $j\neq i$, then $xz$ represents the arc $h_i\to h_j$ of $D$.
Since no arc of $D$ leaves $C$, we have $h_j\in V(C)$ in either case.
The unique path of $\mathcal{P}_0$ containing $z$ lies in $H_j$ and hence
belongs to $\mathcal{P}_C$. By Claim~\ref{cl:independent}, $z\notin X$,
so $z$ is an internal vertex of this path.
Each $P\in\mathcal{P}_C$ has exactly $|V(P)|-2$ internal vertices and, by
(\ref{eq:final}), at most $d$ vertices. Therefore
\[
   |N_G(X)|\leq\sum_{P\in\mathcal{P}_C}\big(|V(P)|-2\big)
   \leq |\mathcal{P}_C|(d-2)=k(d-2).
\]
Since $X$ is an independent set of $2k$ vertices with $k\geq 1$,
this contradicts the hypothesis (\ref{eq:even}). Thus some spanning tree with $r$ leaves
has leaf distance at least $d$.
\end{proof}

\begin{proof}[\proofname\ of Theorem~\ref{thm:Kaneko}]
Let $k$ be a positive integer and let $X$ be an independent set of $2k$ vertices in $G$.
Let $S=N_G(X)$. Since $G$ is connected and has at least two vertices, each
vertex of $X$ has a neighbor, so $S\neq\emptyset$.
As $X$ is independent, $X\cap S=\emptyset$. Thus every vertex of $X$ remains
in $G-S$, whereas all its neighbors are deleted. Hence each vertex of $X$
is isolated in $G-S$. Applying (\ref{eq:Kaneko}) to $S$, we obtain
\[
   2k=|X|\leq i(G-S)<\frac{2|S|}{d-2}
   =\frac{2|N_G(X)|}{d-2}.
\]
Since $d-2>0$, we obtain $|N_G(X)|>k(d-2)$.
As $k$ and $X$ are arbitrary, condition (\ref{eq:even}) holds.
By Theorem~\ref{thm:main}, $G$ has a spanning tree with leaf distance at least $d$.
\end{proof}

\vspace{5mm}
\noindent
{\bf Declaration of competing interest}
\vspace{3mm}

The authors declare that they have no known competing financial interests or
personal relationships that could have appeared to influence the work reported in this paper.

\vspace{5mm}
\noindent
{\bf Data availability}
\vspace{3mm}

No data was used for the research described in the article.

\end{document}